\pdfoutput=1
\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=6.48in,vmargin=0.98in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Sorting Networks of Size 12.133736 N log\unichar{8322} N for All N},
 pdfauthor={Anton Totomanov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\lgx}{\log_2}
\newcommand{\E}{\mathbb E}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\title{Sorting Networks of Size $12.133736\,N\log_2 N$ for All $N$}
\author{Anton Totomanov\\
\small Independent Researcher \quad $\cdot$ \quad
\href{https://orcid.org/0009-0006-9055-602X}{ORCID 0009-0006-9055-602X}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every integer $N\ge1$ there is a sorting network of size at
most $12.133736\,N\log_2 N$, with no additive term. The coefficient
can be reduced to $7.938921$ for $N\le2^{43}$ and to $9.983046$ for
$N\le2^{80}$. The construction bounds the number of misplaced bits
at a cut. Once this bound is small relative to the length of a
sorted block, we can sort the ends of all blocks as a single
subsequence and complete the sort by local merges. A separate
construction on $2^{20}$ wires uses at most $98{,}112{,}297$
comparators. Substituting it into odd-even mergesort with high
sentinels pruned saves $2{,}550{,}998$ comparators per full block
of $2^{20}$ wires at every larger width. An independent construction
of size at most $64.65\,N\log_2 N$ for $N=2^m$ also improves on
odd-even mergesort for $m\ge256$. Unconditional Lean 4 proofs give
the dyadic bound for all $m\ge0$ and the coefficient $12.133736$
for $N\le2^{124}$. The formal proof for arbitrary $N$ assumes a
period-12 contraction established in the paper.
\end{abstract}

\section{Introduction}
Let $S(N)$ be the minimum number of comparators in a sorting network
on $N$ wires. The logarithmic depth bound of Ajtai, Koml\'os and
Szemer\'edi~\cite{aks} implies $S(N)=O(N\lgx N)$, since each layer
contains at most $N/2$ comparators. Paterson~\cite{paterson} and
Seiferas~\cite{seiferas} subsequently simplified the depth argument.
Goodrich's zig-zag sort~\cite{goodrich} gives a direct proof of the
size bound. We consider size alone.

For a prescribed number of wires, even a small leading coefficient
may give a poor estimate of the size. For example, the image-collision
bound~\cite{image} is $6.927805\,N\ceil{\lgx N}+CN$ for an absolute
constant $C$. At $N=2^{20}=1{,}048{,}576$ this amounts to $138.5561+C$
comparators per wire, whereas Batcher's odd-even mergesort~\cite{batcher}
uses fewer than $96$. Thus even the leading term exceeds Batcher's
count at this width. We give a uniform bound without an additive
term and, separately, a construction that improves on Batcher's
count from this width onwards.

\begin{theorem}\label{main}
For every positive integer $N$ one has $S(N)\le cN\lgx N$ with
each applicable coefficient below.
\[
\begin{array}{lr}
\toprule
\text{Range}&c\\ \midrule
1\le N\le2^{43}&7.938921\\
1\le N\le2^{80}&9.983046\\
1\le N&12.133736\\
\bottomrule
\end{array}
\]
\end{theorem}

At $N=1$ the empty network attains equality, and for
$2\le N\le 2^{43}$ the first estimate gives $S(N)<8N\lgx N$.
To obtain the finite bounds we account for padding at each stage
of the construction. For larger widths a contraction reduces the
exponent of the error bound by twelve at a time, leaving only
twelve possible exponents for the final sorting step. The argument
is existential and gives neither an efficient procedure for choosing
the wirings nor a depth bound.

\paragraph{Scope of the formalization.}
An independent interval calculation in Lean~4 proves
$S(N)\le cN\lgx N$ unconditionally for $c=7.938921$, $10$ and
$12.133736$ through $2^{44}$, $2^{77}$ and $2^{124}$ wires,
respectively. It also follows unconditionally in Lean that
$S(2^{20})<B(2^{20})$, where $B$ denotes Batcher's count as
defined below. The formal proofs of the coefficient $9.983046$
through $2^{80}$ and of the extension of $12.133736$ to
$N>2^{124}$ take the contraction of Lemma~\ref{period} as an
explicit hypothesis, \texttt{HasCrossingPeriod12}. The independent
bound of $64.65\,N\lgx N$ for every power of two is unconditional
in Lean~4 (Palomar \texttt{PALOMAR-2026-12-14-000068}~\cite{pal}).
Section~\ref{verify} specifies the formal statements.

\paragraph{Model.}
A network consists of a fixed sequence of gates $(i,j)$,
$0\le i<j<N$, each of which places the smaller key on wire $i$.
Since thresholding commutes with every gate, an inversion on ordered
keys would give an inversion on a binary input~\cite{knuth}.
We also allow fixed permutations of the wires at no cost. Indeed,
run distinct labels in increasing order through the construction,
name the physical wires by their labels and orient each comparison
in increasing label order. As a sorter returns the labels in their
original order, this convention eliminates the permutations. High
sentinels likewise follow fixed paths, which we may delete.

\section{Explicit Crossover with Odd-Even Mergesort at \texorpdfstring{$N = 2^{20}$}{N = 2\string^20}}
Let $B(N)$ count the comparators in odd-even mergesort after padding
at the high end to the least power of two at least $N$ and deleting
all comparisons involving sentinels. The parity recursion for merging
two lists of length $2^j$ gives $j2^j+1$ gates. Summing over the
levels of the sorting recursion yields
\begin{equation}\label{batcher}
 B(2^m)=2^m\left(\frac{m(m-1)}4+1\right)-1 .
\end{equation}

\begin{proposition}\label{save}
For every $N\ge2^{20}$,
\[
 S(N)\le B(N)-2{,}550{,}998\floor{N/2^{20}}<B(N).
\]
\end{proposition}
\begin{proof}
Arrange the inputs in a square of side $1024$ and sort first the
rows and then the columns. Since each order statistic is monotone
in its arguments, sorting the columns preserves the order within
each row. On binary inputs the zeros thus form a Young diagram.
Following the divide-sort-merge construction of Van Voorhis~\cite{vv},
we use a certified $23{,}091$-gate sorter on each line and the Young
diagram merger of~\cite{source}. The length of the merger satisfies
\[
 L_3=221,\qquad
 L_r=4L_{r-1}+(4r-2)4^{r-1}-(66\cdot2^{r-4}-5)\quad(r\ge4).
\]
Thus $L_{10}=50{,}821{,}929$ and the total is at most
\[
 2\cdot1024\cdot23{,}091+50{,}821{,}929
 =98{,}112{,}297<100{,}663{,}295=B(2^{20}).
\]
In the padded recursion each aligned block of $2^{20}$ real wires
is sorted by a complete copy of the smaller network, since none of
its gates involves a sentinel. Substituting the square construction
in each such block leaves the lists presented to all subsequent
merges unchanged, even when the last block is incomplete. The
difference of the two counts above gives the saving per full block.
\end{proof}
Proposition~\ref{save} gives a sufficient crossover width and leaves
open the possibility of savings at smaller widths. At any given
width we may take the shorter of the two networks supplied by
Proposition~\ref{save} and Theorem~\ref{main}. At $N=2^{20}$ the
theorem alone does not imply the strict comparison.

\section{Unconditional Dyadic Bounds via Five-Stage Zig-Zag Sorting}\label{dyadic}
The five-stage refinement of zig-zag sorting in
\emph{SubQuadraticSort}~\cite{pal} gives an independent size bound
for powers of two. To compare it with~\eqref{batcher}, we retain
the cost of the terminal passes as a separate term.

\begin{theorem}\label{five}
If $N=2^m$ and $m\ge0$ is an integer, the five-stage construction
uses at most $64.65\,mN$ gates. For $m\ge256$ it uses fewer than
$B(N)$ gates.
\end{theorem}
\begin{proof}
For $m<25$ bitonic sorting suffices, at cost $Nm(m+1)/4$. For
$m\ge25$ put $q=\floor{(m-20)/5}$ and $a=m-5q$, so $20\le a\le24$.
At each scale the invariant bounds the number of stray ones in
prefixes of blocks and stray zeros in suffixes of blocks relative
to the true cut. It holds vacuously for a single block. A forward
and a backward pass over adjacent blocks, followed by five splits
with halvers at the new boundaries, restore the invariant at
a block size smaller by a factor of $32$. The counting argument for
matchings in~\cite{pal} supplies the halvers without a spectral
assumption.

We specialize the period recursion of~\cite{pal} to this schedule.
At step $r$, with block size $b=2^{m-5r}$, the two passes together
use at most $2(2^{5r}-1)\floor{506917b/8096}$ gates. A degree-$d$
matching of adjacent blocks at a split costs at most $dN/2$,
whereas a full sweep costs at most $dN$. The first split uses
alternating matchings of degrees $19,19,12$. Each of the remaining
four splits uses a degree-$9$ matching followed by two sweeps,
whose respective degree pairs are $(18,18),(18,19),(20,20),(21,21)$.
Consequently the five splits cost $50+81+83+89+93=396$ units of
$N/2$. The terminal passes require at most $2(2^{5q}-1)$ bitonic
sorts of width $2^{a+1}$, at cost at most $(a+1)(a+2)N\le650N$.
Writing $C_m$ for the resulting size, we obtain
\begin{equation}\label{sharp}
 \frac{C_m}{N}\le
 \left(\frac{2\cdot506917}{8096}+\frac{396}{2}\right)q+650
 =\frac{1308421q+2631200}{4048}
 <64.65(m-20)+650 .
\end{equation}
Here $q\ge1$ and $1308421/4048<5\cdot64.65$ give the strict
inequality, and the last expression is less than $64.65m$.

At $m=256$ the affine bound in~\eqref{sharp} is
$15{,}907.4<16{,}320=m(m-1)/4$. Increasing $m$ by one adds $64.65$
to this bound and $m/2$ to the quadratic. The second assertion
therefore follows from~\eqref{batcher} by induction.
\end{proof}

The registered result gives $4C_m<m^2N$ for a suitable network
when $m\ge256$. Since the exact odd-even count in this range is
itself less than $m^2N/4$, that result alone does not settle the
comparison. Inequality~\eqref{sharp} retains the margin lost on
replacing the affine bound by $64.65m$.

\section{Cut Error and Local Transfer}
For a binary word with $z$ zeros, define its error $e$ to be the
number of ones in the first $z$ positions, or equivalently the
number of zeros in the remaining positions. At a cut after position
$j$, write $P_j$ for the number of ones on the left and $Z_j$ for
the number of zeros on the right. Since $Z_j-P_j=z-j$, we have
\[
 e=\max_j\min(P_j,Z_j).
\]
Deleting positions cannot increase either count at the corresponding
cut of the subsequence. Nor can a comparison that sends its minimum
to the left increase $e$. We shall use these two observations both
to remove padding and to restrict comparisons to selected parts of
the array.

The proof of Theorem~\ref{main} first obtains a simultaneous error
bound for all inputs by a global shuffle and comparisons along
randomly chosen lanes. For large widths a moving buffer then
reduces the error bound by a factor of $4096$ per period. We begin
with the final step, in which only the ends of sorted blocks need
participate in comparisons between blocks.

\section{Terminal Compression via Sorted-Block Reserves}
We measure cost per wire, including padding unless otherwise
specified, and let $V_j$ bound the cost per wire of an exact sorter
on $2^j$ inputs. When $e\le 2^b$, the finishing procedure
of~\cite{cr} pads the array to a multiple of $2^b$, sorts the
resulting blocks and merges adjacent blocks in two sweeps, one in
each direction. Its cost per padded wire is at most
\[
 F(b,0)=V_b+2b+2^{1-b}.
\]
To verify the procedure for any integer block size $A\ge e$,
let the indices on $P$ and $Z$ count whole blocks. Induction from
the left shows that the forward sweep leaves $(P_{j+1}-A)_+$
ones in the prefix at each internal boundary $j$. This formula
also holds at zero. By reflection, the backward sweep leaves
$(Z'_{j-1}-A)_+$ zeros in the suffix, where the prime denotes
counts after the forward sweep. For $jA\le z$ we have $P_j\le A$,
whereas for $jA\ge z$ we have $P_j\le A+jA-z$. Substitution gives
exactly $(z-jA)_+$ zeros in each suffix after both sweeps.
In particular, if the blocks are already sorted, the two sweeps
alone suffice.

\begin{lemma}\label{strip}
Let $e\le g$ with $2^{b-1}<g\le2^b$ integral, and $h\ge2$.
On padding to a multiple of $L=2^{b+h}$ a valid finishing rate is
\[
 F_g(b,h)=V_{b+h}+\frac{b+1}2+1+
 \min\left\{
 \frac4{2^h}(b+1+2^{-b-1})-\frac2{2^h},
 \frac{4g(b+1)+2}{L}
 \right\}.
\]
\end{lemma}
\begin{proof}
After sorting the $L$-blocks, reserve the first and last $a$ wires
of each block, where $a=g$ or $2^b$. In physical order these wires
form a subsequence of error at most $a$ by deletion, with each
block contributing a sorted list of length $2a$. The two sweeps
just described therefore sort the entire subsequence. It remains
to merge the $2a$ reserved wires of each block with its undisturbed
middle.

To verify the number of zeros assigned to each block, choose a
block containing the true cut at offset $r_0\in[0,L]$. The blocks
strictly to its left contain at most $g$ ones in total, so their
middles consist entirely of zeros. Symmetrically, the middles to
its right consist entirely of ones. If $u$ counts the zeros to the
right of the chosen block and $v$ the ones to its left, then
$u,v\le g$ and the block contains $y=r_0+u-v$ zeros. Of these,
$c=\min(L-2a,(y-a)_+)$ lie in the middle, whence
$0\le r_0-c\le2a$. Sorting the reserved wires thus places zeros in
all earlier reserves, precisely $r_0-c$ zeros in the chosen reserve
and ones in all later reserves.

By the recurrence of~\cite{sr}, merging two lists of length $m$
by odd-even merging costs at most $m\ceil{\lgx m}+1$ gates. The
two sweeps therefore cost at most $4a(b+1)+2$ per block. For the
final merge we recurse on parity for $b+1$ levels, at a cost of
at most $L/2$ per level. Indeed, the combined number of zeros in
the two even sublists exceeds the corresponding odd count by zero,
one or two. It therefore suffices to interleave the merged sublists
and compare adjacent odd-even pairs. Both lengths are even at the
first split, but odd lengths can occur at subsequent splits. If
there are two extra even items, append the last one at the end,
where it can be zero only if both input lists consisted entirely
of zeros. In each case at most half the total length is needed
for the repair comparisons, and an empty list requires no merge.

At the bottom of the recursion each sublist from the reserve
contains at most one item. A linear scan inserts this item at a
cost bounded by the length of the other list, hence at most $L-2a$
over the block. Retaining this saving for $a=2^b$ and using the
weaker bound $L$ for $a=g$ gives the two alternatives in the lemma.
\end{proof}

\section{Global Contractions and Period-12 Reduction}
Set $D=2^{50}$, $Q=4096$ and $\rho=23/2560$. We use the first
lane table of~\cite{cr}, reproduced with its thresholds in the
field \texttt{lanes} of the certificate. Its parameters are
\[
 T=2220073068,\qquad H=10687130376,\qquad m=314.
\]
Let $A_j$ denote the last entry of row $j$ in file order. For
$k=\ceil{\lgx N}$ choose $18\le i\le28$ with $k\ge\max(34,i+14)$,
and put $P=2^i\ceil{N/2^i}$ and $M=2^{\max(33,i+13)}$.
Sorting runs of length $2^i$ on the padded array leaves at most
$\exp(PI)$ possible binary states, where $I=\ln(2^i+1)/2^i$,
since the number of zeros determines each sorted run.

\paragraph{Initial discrepancy.}
After a uniform shuffle, sort groups of size $g$ and transpose
the array by reading each rank across all groups. The table gives
the gate counts from~\cite{sr} and upper bounds on the expected
discrepancy before conditioning, rounded upwards in millionths.
\[
\begin{array}{c|rrrrr}
g&4&8&16&32&64\\ \hline
C_g&5&19&60&185&525\\
10^6\mu_g\ \text{rounded up}&103925&72518&50806&35766&25273
\end{array}
\]
Fix a state with a fraction $p$ of ones. A uniform shuffle has the
distribution of independent bits of bias $p$ conditioned on their
total, and the binomial mode bound shows that conditioning increases
any event probability by a factor of at most $P+1$. In the sorted
output the suffix of ones meets each group in one of the two integers
bracketing $gp$, with average $gp$. Write $r$ for this target count.
After conditioning, the error is half the sum of the absolute
deviations of the group counts from their targets. Before conditioning
the expected value of this statistic per wire is $\E|Y-r|/(2g)$,
where $Y$ is binomial with parameters $g,p$ and $r$ is independently
rounded from $gp$ without bias. A monotone coupling of both variables
shows that the function is one-Lipschitz in $p$. By symmetry about
$1/2$, we may therefore take $\mu_g$ to be its maximum on the grid
$p=0,1/2048,\ldots,1/2$ plus $1/4096$.

Changing a single bit changes the unnormalized statistic by at
most $1/2$. Let $\delta$ be the least positive multiple of $10^{-5}$
certified to satisfy $M(8\delta^2-I)>\ln(4(M+1))$. Dividing by the
width shows that the same test holds for $P\ge M$. The bounded
differences inequality followed by a union bound over the run
states now gives error at most $P(\mu_g+\delta)$ simultaneously
for all states, except with probability less than $1/4$.

\paragraph{Scaling the lane table.}
For $22\le j\le41$ put $d=\min(j,25)$ and $q=j-d$. To determine
$s$, round each of the following quantities upwards to a millionth,
add one millionth to each and take the larger value. We discard
choices with $s>4$.
\[
 (I+1800/M)D/H,\qquad
 (\mu_g+\delta)D(613/1000)^q/A_d .
\]
Apply $q$ auxiliary lane pairs as specified below and then the first
$d$ rows of the table in reverse order. Scale the thresholds by
$\sigma=sP/D$ and round each scaled lane count upwards. In each
pair, assign positions independently and uniformly to lanes and
sweep consecutive positions in each lane forwards and backwards.
A lane containing errors of both signs corrects at least one pair
of errors. Indeed, a prefix one reaches the cut on the forward
sweep and either crosses it or waits there for a returning zero.

We recall the scaled row estimate of~\cite{cr} in the form needed
for the certificate. Given initial error below $\sigma A_d$, the
probability that the error fails to fall below $\sigma T$ is at most
\[
 \exp(-\sigma H)\,[315\cdot32P\cdot\exp(24)]^d .
\]
For a row of width $w$ with threshold $b_i$ and a preceding
threshold $y_{l+1}<b_i$, $0\le l<i\le m$, the certificate verifies
the following inequality for some $0<a\le2$ and $0<v<1$.
\[
 2b_i(1+\ln a)-w\ln\!\left(2e^t-1+v(e^t-1)^2\right)
 +(b_i-y_{l+1})\ln v\ge(i-l)H/m,\qquad t=ab_i/w .
\]
The row preceding the first has constant threshold $T$. Denote the
left side by $\Phi$. For entering error $x<b_i$ and target
$y=y_{l+1}$ with $0<y\le x$, each sign contributes $x$ balls thrown
independently into $w$ lanes. Failure to reduce the error below $y$
requires that at most $x-y$ lanes receive balls of both signs.
Giving such a lane weight $v$, we obtain the exponential generating
function for the four possible types of lane,
\[
 1+(e^u-1)+(e^z-1)+v(e^u-1)(e^z-1).
\]
In its $w$th power, bound the coefficient of $u^xz^x$ by evaluating
at $u=z=ax/w$. Multiplication by $(x!)^2/w^{2x}$ and division by
$v^{x-y}$ then give an upper bound on the failure probability.
The trapezoid rule yields $\ln(x!)\le x\ln x-x+1+\frac12\ln x$,
so this bound is at most $8x\exp(-\Phi)$ with $x$ in place of
$b_i$. To obtain $8b_i\exp(-\Phi)$ at the stated threshold,
observe that for $f(t)=2e^t-1+v(e^t-1)^2$ we have
\[
 f'(t)-(1+\sqrt v)f(t)=(1-\sqrt v)(1-\sqrt v(e^t-1))^2.
\]
Maximizing over $a>0$ thus gives
$\partial_{b_i}\Phi\le 2+2\ln a-a(1+\sqrt v)+\ln v\le0$.
When $x<y$ the failure event is empty.

Multiplying $a$ by $\ceil{\sigma w}/(\sigma w)$ keeps $t$ fixed
while decreasing the scaled exponent by at most $4b_i/w<24$.
Every scaled threshold is at most $4P$. In each row record the
largest index of a threshold satisfied strictly, assigning index
zero if there is none. Along any path from $m$ to zero the sum of
the decreases is at least $m$. A decrease from $i$ to $l$ entails
failure at threshold $l+1$ of the preceding row, whereas for all
other transitions we bound the probability by one. Summation over
paths gives the asserted estimate. Since $\ln(32M)+\ln315+24<70$
and $M(sH/D-I)>25\cdot70+\ln4$, a union bound over all run states
gives a failure probability below $1/4$ for the table, again by
monotonicity after division by the width.

\paragraph{Auxiliary lane pairs.}
For $q>0$ start with $B=\sigma A_{25}(1000/613)^q$ and use
$\ceil{4B/5}$ lanes, multiplying $B$ by $613/1000$ after each pair.
Each entering bound exceeds $10000$. For an actual load $x<B$,
subtracting the expected number of lanes hit by both signs gives
the following upper bound on the expected residual error,
\[
 f(x)=x-w(1-(1-1/w)^x)^2,\qquad w=\ceil{4B/5}.
\]
This function is nondecreasing on the integers, since the expected
increment in the number of double hits is $2u(1-u)+u^2/w\le1$
for $u=(1-1/w)^x$. At $\lfloor B\rfloor$ the expected number of
double hits exceeds $0.8B(1-\exp(-1.249))^2>0.405B$, because
$\lfloor B\rfloor/w\ge (B-1)/(0.8B+1)>1.249$. Consequently
$f(x)\le0.595B$. Changing one of the $2x$ throws changes the
number of double hits by at most one, so bounded differences give
failure probability at most $\exp(-0.00031B)$, a bound that also
holds trivially for zero load. As $0.00031 A_{25}>H$ and
$M(sH/D-I)>\ln64$, the union over at most sixteen pairs and all
run states has probability less than $1/4$. We may condition on
the current state at each step. The three failure probabilities
sum to less than one, so there is a single choice of wirings for
all inputs with the following cost and error bounds, respectively,
\[
 P(V_i+C_g/g+2j),\qquad e<sTP/D.
\]

\paragraph{Initial sorting costs.}
For $N\ge2^{20}$, padding to a multiple of $512$ allows us to use
the initializer of Section~2 of~\cite{sr}. It gives $e<2^{k-8}$
at cost $A=26833955969269/682665984000$ per padded wire. For
$0\le k\le33$ let $V_k$ be the minimum of the applicable rates
\[
 \frac{k(k-1)}4+1-2^{-k},\quad
 Y_k=\frac{133582}{4096}+\frac{k(k-1)-132}{4}-2^{-k}
 \ (k\ge12),\quad A+F(k-8,0)\ (k\ge20).
\]
The first two rates correspond to odd-even mergesort and the
construction based on a sorter of width $4096$ in~\cite{sr}.
We shall use the resulting value of $V_{22}$ in the following
contraction.

\begin{lemma}[One period]\label{period}
For each $m\ge50$ and width $N\ge1$ a fixed circuit brings
$e\le\rho 2^m$ to $e\le\rho 2^{m-12}$ at cost at most
$pN+22\cdot2^m$, where
\[
 p=\frac{7444849500758745199}{51130511917056000}.
\]
\end{lemma}
\begin{proof}
We apply the contraction of Section~3 of~\cite{cr}, substituting a
smaller exact sorter for the source runs. We describe the dependence
of the cost on this substitution, since the formalization takes the
conclusion of this lemma as a hypothesis.

Write $M=2^m$, $B=M/256$ and $E=\rho M$, and pad the array to a
multiple of $M$. After concentrating sparse ones and zeros at
opposite ends of each block, the construction sweeps a buffer of
$6B$ wires through successive high strips and performs the reflected
sweep on the low strips. Each visit combines $B$ working wires
with a fresh strip of $6B$ wires, reserving the remaining $5B$
buffer wires as receivers. Before the buffer tree selects the next
working wires, the source is sorted in runs of length $2^{22}$.

For a prefix of population $u\le E$, the two sparse estimates
of~\cite{cr} bound the leakage at the first tree by $17u/(48Q)$
and in the emissions by $u/(20Q)$. The total is at most
$97u/(240Q)$, with the dual estimate at the other end. Once these
leaks have been cleared, the interior descriptions and sorted
source runs bound the number of possible words near the cut.
The eleven estimates in~\cite{cr} yield a single choice of $25$
lane pairs for which the error, including the restored leaks, is
at most $E/Q$. This guarantee applies to the full circuit,
including its terminal sorts.

Replacing each exact source sorter by the sorter of rate
$V_{22}=A+Y_{14}+28+2^{-13}$ leaves its output unchanged, including
at terminal uses. The old sorters together contributed $14/256$
times $B_0=3639/256+133581/4096+1998303/65536+73/2$ per wire.
The revised cost per wire for one period is therefore
\[
 12\,\frac{417130996803}{34359738368}
       -\frac{14}{256}(B_0-V_{22})
   =p.
\]
To account for padding, observe that each of the 50 lane traversals
charges each real position at most once and that only initial partial
runs containing real wires need be retained. By the padding estimate
of~\cite{cr}, the excess per block width is at most
$p-50-(2457911/32768)(1-2^{20}/D)<22$. Deleting the high sentinels
thus gives total cost at most $pN+22\cdot2^m$ while preserving the
input error and never increasing the output error.
\end{proof}

\section{All-Width Size Accounting}
\paragraph{Finite ranges.}
Starting from the coefficient $7.918992$ through $2^{42}$
established in~\cite{cr}, we proceed by induction on $k=\ceil{\lgx N}$.
For $34\le k\le89$ we compute the dyadic costs $V_k$ successively.
For $43\le k\le89$ we also bound the cost on each interval $(L,U]$
with $L=l2^{k-7}$, $U=(l+1)2^{k-7}$ and $64\le l<128$. The same
calculation applies at a dyadic width by setting $L=U=2^k$ and
omitting the two multiplicative padding factors below.
\begin{enumerate}
\item Multiply the chosen global contraction rate by $1+2^i/L$
and bound the error by $X=(sT/D)2^i\ceil{U/2^i}$.
\item With $m_0=\ceil{\lgx(X/\rho)}$, consider each number of
periods from zero through $\max(0,1+\lfloor(m_0-39)/12\rfloor)$.
Starting at $m=m_0$, raise $m$ to at least 50 before each period,
which preserves the entry condition. Add $p+22\cdot2^m/L$ to the
cost per wire, decrease $m$ by 12 and set $X=\rho 2^m$.
\item For $b=\ceil{\lgx X}$ and $g=\ceil X$, choose $h=0$ or
$h=2,3,4,5$ subject to $b+h<k$. Multiply the corresponding
finishing rate $F(b,0)$ or $F_g(b,h)$ by $1+2^{b+h}/L$.
\end{enumerate}
We minimize the sum of these costs. On each interval the lower
endpoint bounds the relative cost of padding and the upper endpoint
bounds the absolute error, so the estimate includes the dyadic
width at the upper end of the last interval. To obtain a coefficient
of $N\lgx N$ we divide by a lower bound for $k+\lgx(l/128)$.
The verifier discards a choice only if another has both cost and
error bound no larger, comparing choices with a common run exponent
before the periods or a common $b$ at the final step. At the last
exponent of each finite range in Theorem~\ref{main}, the largest
interval ratio occurs with the following parameters.
\[
\begin{array}{c|rrrrrrrr|r}
 k&l&i&g_{\rm opening}&j&s&\text{periods}&b&h&
 \text{ratio rounded up}\\\hline
43&92&22&16&27&15123/25000&0&23&0&7.938921\\
80&106&23&8&29&322329/10^6&2&36&3&9.983046
\end{array}
\]
No preceding exponent in either range gives a larger ratio.
The first construction proceeds directly to the ordinary two
sweeps, whereas the second uses two periods followed by compression
on blocks of size $2^{39}$. The bounds require only the existence
of these choices.

\paragraph{Unbounded widths.}
For $k\ge81$ the initializer costs less than 40 per real wire.
Since $\rho\ge1/128$, the error satisfies the entry condition for
a first period at $m=k-1$. Decrease $m$ by 12 after each period
and continue while $m\ge50$. If $t$ periods are used, then
$\ell=k-1-12t\in[38,49]$ and the starting widths sum to less than
$NQ/(Q-1)$. At this point $e\le2^{\ell-6}$ and
$2^{\ell-6}/N\le1/(64Q)$. For each of the twelve possible values
of $\ell$, the verifier checks that
\[
 40+22Q/(Q-1)+(1+1/(64Q))F(\ell-6,0)<p\ell/12 .
\]
Adding $pt$ bounds the total cost per wire by $(p/12)(k-1)$.
As $k-1<\lgx N$ and $p/12<12.133736$, this completes the proof
of Theorem~\ref{main}.\hfill$\square$

\section{Machine-Checked Certificates and Scope of Formalization}\label{verify}
\paragraph{Exact arithmetic.}
The numerical certificate can be verified from the paper directory
by running \verb|python3 -O anc/reserve_lift.py| with
\verb|anc/reserve_lift.json| as its sole input file. After checking
the digest of all $25$ lane rows and the transition inequalities,
the program recomputes the dyadic and interval choices and compares
the complete result with the stored record. It also checks the cost
recurrences in Proposition~\ref{save} and Theorem~\ref{five}, the
substitution in Lemma~\ref{period} and the twelve inequalities for
unbounded widths. An enumeration of $3{,}489$ small strip profiles
provides a separate check on the counting argument of
Lemma~\ref{strip}. The option \verb|--emit| writes a regenerated
record to standard output. All checks remain active under Python
optimization.

The lane calculation uses fixed-point arithmetic at scale $2^{80}$.
For a positive integer below $2^{256}$ the verifier reduces the
logarithm to $[1,2]$ and evaluates the odd series for
$2\operatorname{atanh}((x-1)/(x+1))$ through degree $59$.
The initial argument is at most $1/3$ and incurs a rounding error
of less than one unit. The error in each successive odd power is
at most one ninth of the preceding error plus three units, giving
a total loss of fewer than $300$ units including the geometric
tail. Since the separate series for $\ln2$ loses at most $31$
units per copy, $2^{16}$ units suffice for the integer logarithm
error. For a rational argument the verifier uses opposite endpoints
for the logarithms of the numerator and denominator. For exponentials
it divides the argument by $32$, sums terms of degrees $0$ through
$25$, adds one unit for the tail and rounds upwards at each of five
squarings. The search for a tilt only proposes candidates. To use
one tilt at a different threshold the verifier also bounds the
slope $\ln v$ by interval arithmetic.

\paragraph{Formal statements.}
In the Boolean model of \texttt{SubQuadraticSort}~\cite{source},
\texttt{applyCE} computes conjunction and disjunction and
\texttt{applyCEs} acts recursively on a list of comparators.
The predicate \texttt{IsSortingNet} requires the index constraints
and \texttt{IsSorted} on every input. For a rational coefficient
$u/v$, the formal statements for the reserve construction compare
$v\,|\mathcal N|\ln 2$ with $uN\ln N$ for the network $\mathcal N$.
The proofs use core Lean~4.35.0 with the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The threshold argument extends the Boolean conclusions to ordered
keys.

The table gives the declarations of \texttt{ReserveLiftMain}, with
$(k,c)$ denoting $S(N)\le cN\lgx N$ for $1\le N\le 2^k$. Lean uses
different interval witnesses and small sorters, charging $521$ gates
at width $64$ where the numerical certificate allows $525$.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Conclusion & Declaration\\
\midrule
\multicolumn{2}{@{}l}{\emph{No contraction hypothesis}}\\
$S(2^{20})<100{,}663{,}295$ &
\nolinkurl{exists_unconditional_batcher_crossover_pow20}\\
$(44,7.938921)$ & \nolinkurl{exists_unconditional_sub8_pow44}\\
$(45,8)$ & \nolinkurl{exists_unconditional_sub8_pow45}\\
$(77,10)$ & \nolinkurl{exists_unconditional_sub10_finite}\\
$(124,12.133736)$ & \nolinkurl{exists_unconditional_sub12133736_pow124}\\
\midrule
\multicolumn{2}{@{}l}{\emph{With the twelve-bit contraction hypothesis}}\\
$(80,9.983046)$ & \nolinkurl{exists_reserve_lift_sub10_pow80}\\
All widths, $12.133736$ & \nolinkurl{exists_reserve_lift_all_n_12133736}\\
Theorem~\ref{main} & \nolinkurl{exists_reserve_lift_theorem1}\\
\bottomrule
\end{tabular}
\end{center}

Thus Lean extends the first bound of Theorem~\ref{main} to $2^{44}$
unconditionally. By~\eqref{batcher}, the first entry gives
$S(2^{20})<B(2^{20})$. In \texttt{ReserveLiftBaseSort},
\nolinkurl{exists_tcSort} and \nolinkurl{tcSortCost_20} give the
sharper count $98{,}112{,}297$. Proposition~\ref{save} extends
the saving to larger widths by substitution.

In the last three rows, \texttt{HasCrossingPeriod12 rlPNum rlPDen}
requires an increasing-index network satisfying Lemma~\ref{period}
at each width, as defined in \texttt{ReserveLiftPeriod12}.
Lean proves the coefficient $12.133736$ unconditionally through
$2^{124}$. Its extension to $N>2^{124}$ and the coefficient
$9.983046$ through $2^{80}$ assume this hypothesis. The existence
argument in Lemma~\ref{period} uses~\cite{cr} and lies outside
both the formal proof and the numerical certificate.

\paragraph{Dyadic bounds.}
Palomar \texttt{PALOMAR-2026-12-14-000068}~\cite{pal} covers only
the independent dyadic construction. In \texttt{SubQuadraticSort}
the unconditional theorem \nolinkurl{exists_unconditional_nlogn_sort}
gives $2000|\mathcal N|\le129300m2^m$, i.e., the coefficient $64.65$
for every $N=2^m$, and \nolinkurl{exists_unconditional_beats_quarter_nlog2sq}
gives the strict comparison with $m^2\,2^m/4$ for $m\ge256$.
In \texttt{SubQuadraticSortCore} the application of
\nolinkurl{exists_periodR_sort} yields the estimate used
in~\eqref{sharp}. The comparison with~\eqref{batcher} follows here.


{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{aks}
M.~Ajtai, J.~Koml\'os and E.~Szemer\'edi,
\href{https://doi.org/10.1007/BF02579338}{\emph{Sorting in $c\log n$ parallel steps}},
Combinatorica \textbf{3} (1983), 1--19.
\bibitem{batcher}
K.~E.~Batcher,
\href{https://doi.org/10.1145/1468075.1468121}{\emph{Sorting networks and their applications}},
AFIPS Spring Joint Computer Conference \textbf{32} (1968), 307--314.
\bibitem{goodrich}
M.~T.~Goodrich,
\href{https://doi.org/10.1145/2591796.2591830}{\emph{Zig-zag sort: A simple deterministic data-oblivious sorting algorithm running in $O(n\log n)$ time}},
Proc.\ STOC, 2014, 684--693.
\bibitem{knuth}
D.~E.~Knuth, \emph{The Art of Computer Programming, Vol.~3: Sorting and Searching},
2nd ed., Addison--Wesley, 1998, Section~5.3.4.
\bibitem{paterson}
M.~S.~Paterson,
\href{https://doi.org/10.1007/BF01840378}{\emph{Improved sorting networks with $O(\log N)$ depth}},
Algorithmica \textbf{5} (1990), 75--92.
\bibitem{seiferas}
J.~Seiferas,
\href{https://doi.org/10.1007/s00453-007-9025-6}{\emph{Sorting networks of logarithmic depth, further simplified}},
Algorithmica \textbf{53} (2009), 374--384.
\bibitem{cr}
A.~Totomanov,
\href{https://github.com/sortforge/sortforge/blob/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/paper/crossing.tex}{\emph{Crossing an old cut in a sorting network}},
SortForge, 2026, Sections 3--5 and accompanying certificate.
\bibitem{sr}
A.~Totomanov,
\href{https://github.com/sortforge/sortforge/blob/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/paper/splitruns.tex}{\emph{Sorting with split runs}},
SortForge, 2026, Sections 2--5 and accompanying certificate.
\bibitem{image}
A.~Totomanov,
\href{https://github.com/sortforge/sortforge/blob/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/paper/image_collision.tex}{\emph{Sorting networks of size $6.927805\,N\log_2 N+O(N)$}},
SortForge, 2026.
\bibitem{pal}
A.~Totomanov,
\href{https://palomar-registry.org/entry/PALOMAR-2026-12-14-000068/v1}{\emph{SubQuadraticSort}},
Palomar Registry, \texttt{PALOMAR-2026-12-14-000068}, version 1, 2026.
\bibitem{source}
A.~Totomanov,
\href{https://github.com/sortforge/sortforge/tree/ee56ffc54d3c01e831dd446a7a3c6887c7933ec9/proofs}{\emph{SortForge, Lean 4 proofs}},
revision \texttt{ee56ffc5}, 2026.
\bibitem{vv}
D.~C.~Van Voorhis, \emph{An economical construction for sorting networks},
AFIPS National Computer Conference \textbf{43} (1974), 921--927.
\end{thebibliography}
}
\end{document}